\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\N}{\mathbb N}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{28 December 2026\qquad DOI: \href{https://doi.org/10.5281/zenodo.25729880}{10.5281/zenodo.25729880}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cc}{\mathfrak c}
\newcommand{\pom}{\emph{The Principles of Mathematics}}

\hypersetup{pdftitle={Russell’s Extension of Cantor’s Theorem Fails for \unichar{"211A}\unichar{94}\unichar{"2115}},pdfauthor={C. M. Hong},pdfsubject={DOI: 10.5281/zenodo.25729880},pdfstartview=FitH,pdfkeywords={Bertrand Russell, Cantor, countability, cardinal arithmetic, Lean 4}}
\title[Russell's Extension of Cantor's Theorem Fails for $\mathbb{Q}^{\mathbb{N}}$]{Russell's Extension of Cantor's Theorem Fails for $\mathbb{Q}^{\mathbb{N}}$}
\keywords{Bertrand Russell, Georg Cantor, countability, cardinal arithmetic, Lean 4}
\IfFileExists{Russell's_Extension_of_Cantor's_Theorem_Fails_for_ℚ^ℕ_Lean.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{Russell's_Extension_of_Cantor's_Theorem_Fails_for_ℚ^ℕ_Lean.zip} >>} file {Russell's_Extension_of_Cantor's_Theorem_Fails_for_ℚ^ℕ_Lean.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (Russell's_Extension_of_Cantor's_Theorem_Fails_for_Q^N_Lean.zip) /UF <FEFF00520075007300730065006C006C00270073005F0045007800740065006E00730069006F006E005F006F0066005F00430061006E0074006F007200270073005F005400680065006F00720065006D005F004600610069006C0073005F0066006F0072005F211A005E2115005F004C00650061006E002E007A00690070> /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [<FEFF00520075007300730065006C006C00270073005F0045007800740065006E00730069006F006E005F006F0066005F00430061006E0074006F007200270073005F005400680065006F00720065006D005F004600610069006C0073005F0066006F0072005F211A005E2115005F004C00650061006E002E007A00690070> \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The Lean archive is embedded in the PDF.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\begin{document}
\begin{abstract}
In 1903 Russell claimed that a series of rational or real algebraic terms remains denumerable in dimension $\omega$. He also credited Cantor with a general rule preserving the common cardinality of the constituent series. Cantor's theorem concerns real intervals, whereas the set of all rational sequences has the cardinality of the continuum. Both of Russell's claims therefore fail if all rational sequences are admitted. A countable example shows why that qualification matters.
\end{abstract}
\maketitle
\raggedbottom
\clubpenalty=10000 \widowpenalty=10000 \displaywidowpenalty=10000
\section{Two additions to the printed text}
In a footnote to \S355 of \pom, Russell attributes a general rule to Cantor. If the number of dimensions is at most $\omega$ and the constituent series have a common cardinality, the resulting series has that same cardinality \cite[p.~375]{R}. The footnote directs the reader to Cantor's paper in volume~II of \emph{Acta Mathematica} \cite[p.~314~ff.]{C2}. Russell illustrates the rule by comparing a space with a finite portion of a line. The comparison holds for real intervals. Applied to rational coordinates, the rule would make the set of all infinite rational sequences countable.

Russell makes the countability claim explicitly in \S287. Having discussed the rationals and the real algebraic numbers, he says that an $n$-dimensional series of such terms, where $n$ is
\begin{quote}
\textquotedblleft a finite number, or the smallest transfinite ordinal, is still denumerable\textquotedblright\ \cite[p.~310]{R}.
\end{quote}
Michael Byrd records both changes in his collation. The manuscript restricted the assertion on p.~310 to finite $n$ \cite[entry 310:7--8]{B}, and the footnote on p.~375 was added in print \cite[entry 375:41--45]{B6}. For independent coordinates, the restriction to finite $n$ is decisive.

\begin{theorem}\label{power}
For a countably infinite alphabet $A$ and positive integer $n$,
\[
 |A^n|=\aleph_0,\qquad |A^{\N}|=2^{\aleph_0}>\aleph_0 .
\]
In particular the second equality holds for rational coordinates.
\end{theorem}
\begin{proof}
Finite positive powers of $\aleph_0$ equal $\aleph_0$. Put $\cc=2^{\aleph_0}$. Restricting the entries to two elements of $A$ gives $\cc$ sequences, so
\[
  \cc\leq \aleph_0^{\aleph_0}\leq \cc^{\aleph_0}
  =2^{\aleph_0\cdot\aleph_0}=\cc.
\]
To see uncountability directly, let $s_0,s_1,\ldots$ be any proposed list of rational sequences. Set $t_i=2$ if $s_i(i)=1$ and $t_i=1$ otherwise. Then $t$ differs from row $i$ at coordinate $i$ for every $i$. Even positive rational entries suffice.
\end{proof}

Russell supplies the essential comparison himself. In \S286 he identifies choices from two values with subclasses of the index class. In \S288 he gives the resulting cardinal for a denumerable index class \cite[pp.~308, 310--311]{R}. Only the admission of all simultaneous choices is at issue.
\section{Which sequences are points?}
Russell's citation on p.~310 offers the strongest evidence for allowing all sequences. In theorem (A$'$) of the paper cited in the footnote, Cantor allows the variables to range independently over the real interval $[0,1]$ \cite[p.~326]{C2}. The resulting identity is $\cc^{\aleph_0}=\cc$. Keeping the independence and replacing each interval by a countably infinite set changes the answer, as Theorem~\ref{power} shows. Russell's other two references concern the enumeration of individual algebraic numbers by height \cite[pp.~306--307]{C1} and a countable union of countable sets \cite[p.~313]{C2}.

In \S360 Russell specifies a complex number of infinite order by assigning a real coordinate to each integer index, with repetitions allowed. To construct a coordinate line he arranges \textquotedblleft all complex numbers\textquotedblright\ that differ only in one coordinate \cite[p.~379]{R}. Although this passage concerns real coordinates, it supports reading the rational case by analogy. The word \emph{all} still leaves open which sequences qualify as points.

Couturat defines the cardinal power $|A|^{|B|}$ by counting all laws assigning one element of $A$ to each element of $B$, for finite or infinite sets \cite[Note~I, p.~224]{C}. This gives contemporary support for the interpretation as a full product. In his 1904 article \cite[pp.~812--813]{CJ} and his book \cite[pp.~128--129]{C}, he confines the comparison across dimensions to continua. This restriction preserves Russell's geometric example.

\subsection*{A countable alternative}
Sections 354--355 describe a progression of finite stages \cite[pp.~374--376]{R}. Counting the finite words at all stages gives a countable set. One can even admit infinite sequences and retain that answer. Take
\[
  S=\{x\in\Q^{\N}: x_i=1\text{ for all sufficiently large }i\}.
\]
Each member is specified by a finite word followed by ones. Every finite word occurs as a prefix, and varying any one coordinate freely leaves the sequence in $S$. The constant sequence $2$ is absent. Thus even complete freedom on each coordinate line leaves open which infinite choices are allowed.

More generally, with choice, a nonempty family of rational sequences closed under finite changes can have any cardinality $\aleph_0\leq\kappa\leq\cc$. A coordinate line gives the lower bound and Theorem~\ref{power} the upper bound. For any such $\kappa$, start with $\kappa$ sequences and adjoin all their finite changes. An original sequence and a finite replacement prefix specify each result. There are countably many such prefixes, so the size remains $\kappa$ since $\kappa\cdot\aleph_0=\kappa$ for infinite $\kappa$.

\smallskip\noindent{\footnotesize\textbf{Formal verification.} Lean 4.37.1 checks the power identities, diagonal argument, countable example and finite-change bounds in \texttt{Countability.lean}. The textual interpretation is a historical judgment. \leanarchive\par}
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. AI assistance on this paper included developing and checking mathematical arguments, searching the literature, running computations and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}